\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,stmaryrd}
\usepackage{microtype}
\usepackage[a4paper,margin=29mm,top=25mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{12485B}
\usepackage[unicode,colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Xuyang Peng},
  pdftitle={Order completeness of the untyped lambda calculus},
  pdfkeywords={lambda calculus, combinatory algebra, order completeness, Hagemann-Mitschke terms, fixed points, Lean 4}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{mapsto}{007C}
  \pdfglyphtounicode{llbracket}{27E6}
  \pdfglyphtounicode{rrbracket}{27E7}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\K}{\mathsf K}
\newcommand{\Scomb}{\mathsf S}
\newcommand{\I}{\mathsf I}
\newcommand{\Y}{\mathsf Y}
\newcommand{\one}{\mathbf 1}
\newcommand{\id}{\mathrm{id}}
\newcommand{\den}[1]{\llbracket #1\rrbracket}
\newcommand{\syn}{\mathrel{\bowtie}}
\newcommand{\sh}{\mathrel{\rightsquigarrow}}
\newcommand{\comp}{\mathbin{\star}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title{Order completeness of the untyped $\lambda$-calculus}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Every consistent $\lambda$-theory, with arbitrary constants, is the exact
equational theory of a nontrivially ordered $\lambda$-model. The order
respects abstraction, and the model can contain any prescribed poset.
Its universally valid term inequalities are precisely the equations of
the given theory. This answers Selinger's order-incompleteness question.
We also disprove Plotkin's conjecture by embedding every nontrivial
combinatory algebra as an antichain in an ordered extension preserving
all identities with coefficients. The key result is that a finite family
of generalized Mal'cev operators forces a combinatory algebra to be a
singleton, even when the equations hold only pointwise. We prove this
by synchronizing two choices of fixed points along overlapping intervals
of the family. We formalize the obstruction, the extension theorem
and the realization of a prescribed theory and poset in Lean~4.
For theories presented on closed terms, the formal statement gives a
nontrivially ordered model with exactly the prescribed closed equations.
\end{abstract}

\section{Introduction}

How much of the order of a model can be detected by equations between
$\lambda$-terms? Selinger proved that in every ordered model with theory
$\lambda\beta$ or $\lambda\beta\eta$, the denotations of closed terms
form an antichain~\cite[Corollary~2.4]{Sel03}. He asked whether some
consistent $\lambda$-theory, possibly with constants, forces the order
on the \emph{whole} model to be discrete~\cite{Sel96,Sel03}. Our answer
is negative. Every consistent theory admits models with
arbitrarily large chains, even when the order must respect abstraction.

We use countably many variables and a set of constants of arbitrary
cardinality. A $\lambda$-theory is an equivalence relation on terms
up to renaming of
bound variables, compatible with application and abstraction and containing
$\beta$-conversion. It is consistent if it distinguishes at least two
terms. An order on a model is a partial order for which application is
monotone in both arguments. It is \emph{nontrivial} if it contains a
strict pair. A \emph{$\lambda$-order} also respects abstraction in the
sense of Section~\ref{sec:lambda}.

\begin{theorem}[Order completeness]\label{thm:main}
Let $T$ be a consistent $\lambda$-theory and $P$ a poset. There is a
$\lambda$-ordered $\lambda$-model $D$ into which $P$ order-embeds.
For all terms $M,N$,
\begin{equation}\label{eq:main}
 M =_T N
 \quad\Longleftrightarrow\quad
 \bigl(\forall\rho\ \den M^D_\rho=\den N^D_\rho\bigr)
 \quad\Longleftrightarrow\quad
 \bigl(\forall\rho\ \den M^D_\rho\le\den N^D_\rho\bigr).
\end{equation}
For a theory on closed terms, restrict~\eqref{eq:main} to closed $M,N$.
In either case a two-element chain $P$ gives a nontrivially ordered model.
\end{theorem}

The model contains the open term algebra of $T$ as an antichain.
Assigning each variable to its own class makes \emph{every} pair of
inequivalent terms incomparable at once. The prescribed comparisons
come from new elements, represented by coordinate projections.

\paragraph{The embedding problem.}
A \emph{combinatory algebra} is a nonempty set $A$ with a total binary
operation, written by juxtaposition and associated to the left, and
elements $\K,\Scomb$ satisfying
\[
               \K xy=x,\qquad \Scomb xyz=xz(yz).
\]
We write $\I=\Scomb\K\K$, so $\I x=x$.
Algebra embeddings preserve application and both distinguished elements.
Call $A$ \emph{extensional} if $ax=bx$ for all $x$ implies $a=b$.
Plotkin~\cite{Plotkin} constructed a model of the $\lambda\beta\eta$-calculus
in which every function on a finite subset is represented by an element.
A strict comparison in that model could be reversed by a represented
function. Thus its only compatible partial order is equality.
Plotkin conjectured that some nontrivial model of the $\lambda\beta\eta$-calculus cannot
even be embedded, as a combinatory algebra, into a nontrivially ordered
combinatory algebra. Selinger called this property \emph{absolute
unorderability}. We obtain the following result.

\begin{theorem}[Ordered extension]\label{thm:ext}
For every combinatory algebra $A$ with at least two elements and every
poset $P$, there is an ordered combinatory algebra $D$ with an algebra
embedding $\iota:A\to D$ and an order embedding $e:P\to D$. The image
of $\iota$ is an antichain. An identity with coefficients in $A$ holds
in $A$ if and only if it holds in $D$ with the coefficients interpreted
by $\iota$. If $A$ is extensional, $D$ is extensional and
\[
                 a\le b \quad\Longleftrightarrow\quad
                 \forall t\in D\ \ at\le bt .
\]
\end{theorem}

Taking a strict pair in $P$ disproves Plotkin's conjecture. The
nontriviality assumption on $A$ is necessary since an embedding of the
one-element algebra would identify $\K$ and $\Scomb$ in the target.
Indeed, if $\K=\Scomb$, then $xz=xz(yz)$ for all $x,y,z$. Taking
$x=\K\I$ and $y=\K b$ gives $\I=b$.

\paragraph{Previous results.}
Lusin and Salibra~\cite{LS} established the existence of orderable
extensions for a class of combinatory algebras. The general question appears as (Q8)
in~\cite{Sal03} and (P20) in~\cite[Section~7.3]{MS}. Restrictions on
the order can obstruct realization. Salibra~\cite[Theorem~4.8]{Sal03} exhibited a theory for
which distinct closed-term values lie in distinct connected components
of the comparability graph. Carraro and Salibra~\cite[Theorem~2.10
and Lemma~3.1(ii)]{CS} gave a consistent pair of equations for which
every connected ordered model is a singleton. This applies in particular
to models with a least element. In
Theorem~\ref{thm:main}, a least point of $P$ need only be least in the
image of $P$.

\paragraph{Proof idea.}
Suppose one freely imposes $u\le v$ and obtains $v\le u$. Selinger
showed how to read a finite sequence of ternary operations from a
derivation of the reverse inequality. These are the generalized Mal'cev
operators. Plotkin and Simpson ruled out a
single operator, and Plotkin and Selinger ruled out two operators
\cite[Theorems~3.7 and~3.8]{Sel03}. In the latter proof the two
fixed-point equations evaluate to the same term because
$m_1 xxy=m_2 xyy$. In a longer chain, the identities connect only
adjacent operations.
We need to compare the two ends.

Section~\ref{sec:algebra} gives the fixed-point argument.
We work with every interval of the sequence. At each end we retain a
code for a unary function that fixes a specified point. Two overlapping
intervals can be combined by arranging that their inner ends pass
\emph{the same code} to a common fixed-point selector. The outer ends
then acquire new codes by composition. Keeping the codes throughout
allows us to work in arbitrary combinatory algebras. We use the resulting
obstruction in a quotient of a polynomial algebra, and use fresh
variables to show that abstraction respects the quotient order.
Section~\ref{sec:models} gives the resulting model of $T$.
Corollary~\ref{cor:var} and Theorem~\ref{thm:dagger} apply the
obstruction to congruence permutability and to parameterized fixed points.

\paragraph{Formalization.}
Section~\ref{sec:lean} relates Theorems~\ref{thm:main}, \ref{thm:ext}
and~\ref{thm:collapse} to the Lean~4 declarations in
\begin{center}
\url{https://github.com/Galuisss/selinger-lean}
\end{center}

\section{The algebraic obstruction}\label{sec:algebra}

A polynomial over $A$ is given by a finite applicative expression in
variables and elements of $A$. We use the same notation for its value
as a function of the variables. For each $n\ge 1$, consider elements
$m_1,\ldots,m_n$ satisfying the \emph{Hagemann--Mitschke identities}
\begin{equation}\label{eq:hm}
 \begin{aligned}
 m_1xyy &= x,\\
 m_i xxy &= m_{i+1}xyy &&(1\le i<n),\\
 m_n xxy &= y .
 \end{aligned}
\end{equation}
These are Selinger's generalized Mal'cev operators. We count ternary
operators, so a chain of length $n$ corresponds to congruence
$(n+1)$-permutability in the theorem of Hagemann and Mitschke
\cite[Theorem~2]{HM}.

\begin{theorem}\label{thm:collapse}
If \eqref{eq:hm} holds for every $x,y$ in a combinatory algebra $A$,
then $A$ is a singleton.
\end{theorem}

Write $d_0(x,y)=x$ and $d_i(x,y)=m_i xxy$ for $1\le i\le n$.
Then $m_i xyy=d_{i-1}(x,y)$ and $d_n(x,y)=y$. If $y\le x$ in a
compatible order, monotonicity in the middle argument gives
\[
              d_{i-1}(x,y)=m_i xyy\le m_i xxy=d_i(x,y)
              \qquad(1\le i\le n).
\]
Chaining yields $x\le y$, so every compatible order is discrete.

Selinger's characterization of absolute unorderability in an algebraic variety
\cite[Theorem~3.4]{Sel03} requires the identities to hold in the
extension obtained by freely adjoining $x,y$. Theorem~\ref{thm:collapse}
uses only their values on pairs in $A$. This distinction will let us
work with polynomial \emph{functions} on $A$ in Section~\ref{sec:ext}.

\subsection{Fixed points and their codes}

For a polynomial expression $t$, bracket abstraction
gives an expression $[z]t$ in the remaining variables such that
$([z]t)a=t[a/z]$. Use $\I$ for $z$, $\K c$ for any other variable or
constant $c$, and $\Scomb([z]u)([z]v)$ for an application $uv$. This
also shows that every polynomial of several variables has a curried
representative in $A$.

An element $t$ is a \emph{code} for the unary function $s\mapsto ts$.
We use the composition code $u\comp v$ and the fixed-point combinator
$\Y$ given by
\[
 u\comp v=\Scomb(\K u)v,\qquad
 \Y=[f]\bigl(([z]f(zz))([z]f(zz))\bigr).
\]
Then $(u\comp v)s=u(vs)$ and $\Y f=f(\Y f)$. Write $\mu z.t=\Y([z]t)$.
We form each bracket abstraction with its parameters still formal.
In particular, using the same expression with equal parameter values
gives equal codes. Two different codes can act identically on every
input.

Simultaneous equations $a=f(a,b)$ and $b=g(a,b)$ with polynomial
right-hand sides have a solution polynomial in any further parameters.
Indeed, put
\[
           b_0(a)=\mu b.g(a,b),\qquad a_0=\mu a.f(a,b_0(a)).
\]
Then $(a_0,b_0(a_0))$ solves both equations by unfolding the two
fixed points. We will use this construction with the parameters
themselves later specialized to fixed points.

\subsection{Synchronizing selectors}

A \emph{selector} for unary polynomials $F,\sigma$ is a unary polynomial
$J$ such that for every code $t$,
\begin{equation}\label{eq:pick}
                      J(t)=F\bigl(t(\sigma(J(t)))\bigr).
\end{equation}
Thus $J(t)$ selects a fixed point of $w\mapsto F(t(\sigma(w)))$.
One example is $J(t)=\mu w.F(t(\sigma(w)))$. The two functions surrounding
$t$ allow composition on either side of the code during the induction.

\begin{definition}\label{def:sync}
For polynomial families of codes $\ell(p),r(p)$, write $\ell\syn r$
if, given any $F,\sigma$ and any two selectors $P,Q$ for $(F,\sigma)$,
there is a solution of
\begin{equation}\label{eq:sync}
              X=P\bigl(\ell(\sigma(X))\bigr)
               =Q\bigl(r(\sigma(X))\bigr).
\end{equation}
We require this also with parameters. For every finite tuple of
variables $\gamma$, the data $F,\sigma,P,Q$ may be polynomial in
$\gamma$ as well as in the displayed arguments, with~\eqref{eq:pick}
holding for every $\gamma$. The solution $X$ must then be a polynomial
in $\gamma$.
\end{definition}

For a family $f$ satisfying $f(p)p=p$, its square
$f^+(p)=f(p)\comp f(p)$ has the same property. A second relation
will control this change of code.

\begin{definition}\label{def:shift}
For $\ell,v$ satisfying this condition, write $\ell\sh v$ if
there exists a binary polynomial $D$ such that
\begin{equation}\label{eq:shift}
                 D(p,p)=\ell(p),\qquad D(p,q)q=v(p)q
                 \quad(p,q\in A).
\end{equation}
\end{definition}

The first equality specifies a code. The second prescribes its action
at just one argument. This lets us replace $v(p)$ by $D(p,q)$ in
a computation whose input is $q$. If later $q=p$, the replacement
code becomes $\ell(p)$. If $\ell\sh v$, then $\ell^+\sh v^+$, witnessed by
\begin{equation}\label{eq:double}
               D^+(p,q)=D(p,v(p)q)\comp D(p,q).
\end{equation}
Indeed $v(p)p=p$ gives $D^+(p,p)=\ell^+(p)$, and
$D^+(p,q)q=D(p,v(p)q)(v(p)q)=v(p)(v(p)q)$.

\begin{lemma}[Joining two intervals]\label{lem:join}
Suppose $f(p)p=p$ for each $f\in\{\ell,u,v,r\}$. Then
\[
   \ell\syn u,\qquad v\syn r,\qquad \ell\sh v,\qquad r\sh u
          \quad\Longrightarrow\quad \ell^+\syn r^+ .
\]
\end{lemma}

\begin{proof}
Take witnesses $D,E$ for $\ell\sh v$ and $r\sh u$, respectively.
Fix the data $F,\sigma,P,Q$ of Definition~\ref{def:sync}. Introduce
two additional parameters $a,b$ and set
\[
        x=\sigma(a),\qquad U=u(x),\qquad
        z=U(\sigma(b)),\qquad V=v(z).
\]
Here and below we write $F\circ V$ for $q\mapsto F(Vq)$ and
$U\circ\sigma$ for $w\mapsto U(\sigma(w))$.

We want the two inner selectors to agree when evaluated at $U$ and $V$.
This suggests taking $Q_L(t)=P(V\comp t)$ and $P_R(t)=P(t\comp U)$.
For the outer selectors we use Definition~\ref{def:shift} to adjust
the codes at the inputs selected by the two fixed points. Define
\begin{equation}\label{eq:four}
\begin{aligned}
 P_L(t)&=\mu w.P\bigl(D(z,t(\sigma(w)))\comp t\bigr),&
 Q_L(t)&=P(V\comp t),\\
 P_R(t)&=P(t\comp U),&
 Q_R(t)&=\mu w.Q\bigl(t\comp E(x,\sigma(w))\bigr).
\end{aligned}
\end{equation}
The left pair selects for $(F\circ V,\sigma)$ and the right pair for
$(F,U\circ\sigma)$. For example, with $w=P_L(t)$ and $q=t(\sigma(w))$,
unfolding the fixed point and using~\eqref{eq:pick} gives
\[
          w=P(D(z,q)\comp t)=F(D(z,q)q)=F(Vq).
\]
For $w=Q_R(t)$ and $q=\sigma(w)$ the calculation is
\[
          w=Q(t\comp E(x,q))=F(t(E(x,q)q))=F(t(Uq)).
\]
The equations for the inner selectors follow directly by composition.

Apply $\ell\syn u$ to the left pair and $v\syn r$ to the right pair.
We obtain solutions $A_L(a,b)$ and $A_R(a,b)$ polynomial in $a,b$
and the original parameters. Take a simultaneous solution of
\[
                     a=A_L(a,b),\qquad b=A_R(a,b).
\]
At this solution the two instances of~\eqref{eq:sync} give
\begin{equation}\label{eq:middle}
 \begin{aligned}
   a&=P_L(\ell(x))=Q_L(u(x))=P(V\comp U),\\
   b&=P_R(v(z))=Q_R(r(z))=P(V\comp U).
 \end{aligned}
\end{equation}
In particular $a=b$, so $z=U(x)=x$. Now unfold the two outer fixed
points in~\eqref{eq:four} at the arguments in~\eqref{eq:middle}. We get
\[
 \begin{aligned}
 a&=P\bigl(D(x,\ell(x)x)\comp\ell(x)\bigr)
    =P\bigl(\ell(x)\comp\ell(x)\bigr),\\
 b&=Q\bigl(r(x)\comp E(x,x)\bigr)
    =Q\bigl(r(x)\comp r(x)\bigr).
 \end{aligned}
\]
Here we used $\ell(x)x=x$ and the code equalities in~\eqref{eq:shift}.
The common value is the required polynomial solution.
\end{proof}

\subsection{From one operator to a whole chain}

For a family $f$ put $f^{[0]}=f$ and $f^{[k+1]}=(f^{[k]})^+$.
The resulting code acts by $2^k$ iterations of $f(p)$ at each $p$.
The recursive definition fixes the bracketing of the composition.

\begin{proposition}\label{prop:sync}
Suppose \eqref{eq:hm} holds. There are polynomial families $\ell,r$
such that $\ell\syn r$ and
\begin{equation}\label{eq:twoid}
                \ell(p)s=s=r(p)s\qquad(p,s\in A).
\end{equation}
\end{proposition}

\begin{proof}
Taking $x=y=p$ in~\eqref{eq:hm} gives $d_i(p,p)=p$ for every $i$.
For each $i$ fix codes
\[
 \begin{aligned}
 C_i(p,q)&=\Scomb(\Scomb m_i(\K p))(\K q),&
 C_i(p,q)s&=m_i spq,\\
 L_i(p)&=C_i(p,p),&
 L_i(p)s&=d_{i-1}(s,p),\\
 R_i(p)&=m_i pp,&
 R_i(p)s&=d_i(p,s).
 \end{aligned}
\]
In particular $L_i(p)$ and $R_i(p)$ both fix $p$.

First, $L_i\syn R_i$. With the data in Definition~\ref{def:sync},
solve the simultaneous equations
\[
 a=P\bigl(C_i(\sigma(a),\sigma(b))\bigr),\qquad
 b=Q\bigl(m_i\,\sigma(a)\,\sigma(a)\bigr).
\]
By \eqref{eq:pick} both sides select the value
$F(m_i\,\sigma(a)\,\sigma(a)\,\sigma(b))$. Thus $a=b$, and substitution
gives~\eqref{eq:sync} for $L_i,R_i$.

Second, for $1\le i<n$ we have
\[
                  L_i\sh L_{i+1},\qquad R_{i+1}\sh R_i.
\]
Take $D(p,q)=C_i(q,p)$ and $E(p,q)=m_{i+1}pq$. At $q=p$ these
are exactly $L_i(p)$ and $R_{i+1}(p)$. At input $q$ we have
\[
  D(p,q)q=m_i qqp=d_i(q,p)=L_{i+1}(p)q,\qquad
  E(p,q)q=m_{i+1}pqq=d_i(p,q)=R_i(p)q .
\]

We claim for every interval $[i,i+k]\subseteq[1,n]$ that
\begin{equation}\label{eq:interval}
                      L_i^{[k]}\syn R_{i+k}^{[k]}.
\end{equation}
The case $k=0$ is the first step above. Given \eqref{eq:interval}
for $[i,i+k]$ and $[i+1,i+k+1]$, we have the four hypotheses of
Lemma~\ref{lem:join} with
\[
  (\ell,u,v,r)=
  (L_i^{[k]},R_{i+k}^{[k]},L_{i+1}^{[k]},R_{i+k+1}^{[k]}).
\]
Indeed, the two $\sh$ relations follow from the second step by
$k$ applications of~\eqref{eq:double}. The conclusion is precisely
\eqref{eq:interval} for $[i,i+k+1]$.

Finally take $\ell=L_1^{[n-1]}$ and $r=R_n^{[n-1]}$. Since $d_0,d_n$
are the two projections, \eqref{eq:twoid} follows.
\end{proof}

\subsection{Passing a value along the chain}\label{sec:transfer}

In the equational $\lambda$-calculus, Plotkin and Simpson~\cite[Lemma~3.6]{Sel03}
used the additional diagonal law $\mu z.f(z,z)=\mu y.\mu z.f(y,z)$
to pass from $\mu z.d_{i-1}(a,z)=a$ to $\mu z.d_i(a,z)=a$.
Here even pointwise equal bodies may give different codes under
bracket abstraction. We use Proposition~\ref{prop:sync} to control
which identity code in~\eqref{eq:twoid} each selector receives.

\begin{proof}[Proof of Theorem~\ref{thm:collapse}]
Fix $\ell,r$ as in Proposition~\ref{prop:sync} and take $\sigma=\id$.
Fix $a\in A$. For each $0\le i\le n$ we construct a polynomial $P_i$
satisfying
\begin{equation}\label{eq:pass}
 P_i(t)=d_i\bigl(a,t(P_i(t))\bigr),\qquad
 P_i(\ell(z))=a\quad\text{for every }z .
\end{equation}
The first equality says that $P_i$ is a selector for $(d_i(a,-),\id)$.
The second prescribes its value on an entire family of identity codes.

Take $P_0(t)=a$. Given $P_{i-1}$, define
\[
 W(c,t,u)=\Y\bigl((m_i a c)\comp(t\comp u)\bigr),
 \qquad P_i(t)=W(a,t,r(a)).
\]
By construction $W(c,t,u)=m_i a c\bigl(t(u(W(c,t,u)))\bigr)$.
Since $r(a)$ acts as the identity, this proves the first part of
\eqref{eq:pass}. For the second, fix $z$ and put
\[
                       Q_z(t)=\mu w.W(tw,\ell(z),t).
\]
If $w=Q_z(t)$, then
\[
      w=W(tw,\ell(z),t)=m_i a(tw)(tw)=d_{i-1}(a,tw).
\]
Thus $Q_z$ and $P_{i-1}$ are both selectors for $(d_{i-1}(a,-),\id)$.
Applying $\ell\syn r$ gives $X=P_{i-1}(\ell(X))=Q_z(r(X))$.
The induction hypothesis gives $X=a$. Unfolding the outer fixed point
in $Q_z(r(a))$ now yields
\[
              a=W(r(a)a,\ell(z),r(a))=P_i(\ell(z)).
\]
This finishes the induction.

At $i=n$, any polynomial $Q$ satisfying $Q(t)=t(Q(t))$ can be paired
with $P_n$. The same argument gives
\begin{equation}\label{eq:last}
                         a=Q(r(a)).
\end{equation}
For arbitrary $a,b\in A$ apply~\eqref{eq:last} first at $a$ with
$Q(t)=\Y(t\comp r(b))$, then at $b$ with $Q(t)=\Y(r(a)\comp t)$.
Both choices have the required property by~\eqref{eq:twoid}.
The results are
\[
                       a=\Y(r(a)\comp r(b))=b . \qedhere
\]
\end{proof}

\section{Ordered extensions}\label{sec:ext}

We adapt Selinger's generated-preorder construction
\cite[Sections~3.1--3.2]{Sel03} to the polynomial functions of the
given algebra. The pointwise form of Theorem~\ref{thm:collapse} is
what permits this choice.

\subsection{Adjoining a poset}

Let $A$ have at least two elements. For a poset $P$ put
$J=P\sqcup\mathbb N$, with the natural numbers reserved for fresh
variables. Let $B$ be the subalgebra of $A^{A^J}$ generated by the
constant functions $\widehat a$ for $a\in A$ and the coordinate
projections $e_j$ for $j\in J$. Thus the elements of $B$ are functions
$A^J\to A$ represented by finite polynomials, with application computed
pointwise. On $B$ take the least compatible preorder $\preceq$
containing $e_p\preceq e_q$ whenever $p\le_P q$.

Concretely, $\preceq$ is the reflexive transitive closure of the steps
\begin{equation}\label{eq:step}
                C(e_p)\ \longrightarrow\ C(e_q)
                \quad(p\le_P q)
\end{equation}
where $C$ is any unary polynomial with coefficients in $B$. Indeed,
an application on either side of a step is another step. Closure under
paths gives monotonicity in each argument and hence joint monotonicity.

Write $f\sim g$ if $f\preceq g$ and $g\preceq f$. This is a congruence.
Set $D=B/{\sim}$ with $[f]\le[g]$ if $f\preceq g$. The resulting order
is compatible. On a constant input $\rho\in A^J$, the two sides of each
step have the same value. Consequently
\begin{equation}\label{eq:anti}
             [\widehat a]\le[\widehat b]\quad\Longleftrightarrow\quad a=b .
\end{equation}
This proves that $\iota(a)=[\widehat a]$ embeds $A$ as an antichain.
Identities with coefficients in $A$ pass to the power with constant
coefficients, then to $B$ and to $D$. They are reflected by $\iota$.

\begin{lemma}\label{lem:cut}
The map $p\mapsto[e_p]$ is an order embedding of $P$ into $D$.
\end{lemma}

\begin{proof}
Only reflection needs proof. Suppose $p\not\le_P q$ and
$e_p\preceq e_q$. Fix a path of steps~\eqref{eq:step} witnessing this
comparison. For $x,y\in A$ evaluate the path at the input
\[
 \rho_{x,y}(j)=
 \begin{cases}
 y&\text{if }j\in P\text{ and }j\le_P q,\\
 x&\text{otherwise}.
 \end{cases}
\]
The path starts at $x$ and ends at $y$. At a step from $C(e_s)$
to $C(e_t)$, either the two projected arguments agree identically
or they change from $y$ to $x$, since $\mathord\downarrow q$ is
downward closed.

Discard steps of the first kind. In each remaining step, evaluate all
coefficients of $C$ at $\rho_{x,y}$ and leave the argument of $C$ as
a variable $w$. This gives a ternary polynomial $c_i(x,w,y)$ over $A$.
Its two values in the path are $c_i(x,y,y)$ and $c_i(x,x,y)$. The
same polynomials work for every $x,y$. If all steps were discarded,
we would have $x=y$ for every pair. Thus there are $n\ge 1$ steps
left, giving
\[
 x=c_1(x,y,y),\qquad
 c_i(x,x,y)=c_{i+1}(x,y,y)\quad (i<n),\qquad
 c_n(x,x,y)=y .
\]
Curried representatives of the $c_i$ now contradict
Theorem~\ref{thm:collapse}.
\end{proof}

\paragraph{Connected components.}
Suppose $\rho\in A^J$ is constant on each connected component of
the comparability graph of $P$. Evaluation at $\rho$ identifies the
ends of every step~\eqref{eq:step}. It therefore descends
to $D$ and is constant on each component of $D$. Such inputs distinguish
points of $P$ in different components. Constant inputs distinguish any
two points of $\iota(A)$. To separate $\iota(a)$ from a projection use
the constant input with value $b\ne a$. Thus every component of $D$
meeting $\iota(A)$ meets it in a single point and misses $e(P)$.

\subsection{Abstraction and extensionality}\label{sec:lambda}

Put $\one=\Scomb(\K\I)$, so $\one at=at$. The \emph{Meyer--Scott
condition} and the \emph{$\lambda$-order condition} are respectively
\begin{align}
  (\forall t\ \ at=bt)&\ \Longrightarrow\ \one a=\one b,
       \label{eq:ms}\\
  (\forall t\ \ at\le bt)&\ \Longrightarrow\ \one a\le\one b .
       \label{eq:ord}
\end{align}
See~\cite[Proposition~6]{Sel02} and~\cite[Section~2.2]{Sel03}.
In a partial order, \eqref{eq:ord} implies~\eqref{eq:ms} by
antisymmetry. To prove~\eqref{eq:ord} in our quotient we will need to
test the pointwise inequality at just one coordinate, chosen after
fixing representatives of the two elements.

\begin{lemma}\label{lem:fresh}
If $A$ satisfies~\eqref{eq:ms}, then $D$ satisfies~\eqref{eq:ord}.
\end{lemma}

\begin{proof}
Fix $j$ in the $\mathbb N$ summand of $J$. For $f\in B$, choose a
polynomial expression $t$ representing $f$ and let $D_j f$ be
represented by $\one([j]t)$, abstracting the $j$th coordinate.
For fixed values of all the other coordinates, any two choices of $t$
give bracket abstractions acting alike on every argument. By
\eqref{eq:ms} they give the same value after applying $\one$.

The map $D_j$ preserves $\preceq$. For a step~\eqref{eq:step}, write
the expression for $C$ with an extra variable $w$ for its argument
and expand its coefficients into polynomials in the coordinates.
Abstract $j$ and apply $\one$, keeping $w$ as a parameter. Substituting
$e_p$ or $e_q$ for $w$ gives $D_j(C(e_p))$ or $D_j(C(e_q))$, since
neither $p$ nor $q$ is $j$. Thus we again have a step of the
form~\eqref{eq:step}.

Now suppose $[f]t\le[g]t$ for all $t\in D$. Choose $j$ absent from
finite expressions for $f,g$. Taking $t=[e_j]$ gives
$fe_j\preceq ge_j$. The abstraction of $fe_j$ acts as $f$ at every
input, so $D_j(fe_j)=\one f$ by~\eqref{eq:ms}. Similarly
$D_j(ge_j)=\one g$. Applying $D_j$ and passing to the quotient yields
$\one[f]\le\one[g]$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:ext}]
The construction and Lemma~\ref{lem:cut} give both embeddings and
preservation of identities. If $A$ is extensional, it satisfies
\eqref{eq:ms} and the identity $\one a=a$. The latter passes to $D$.
Lemma~\ref{lem:fresh} now gives $a\le b$ whenever $at\le bt$ for all
$t$. The converse follows from monotonicity. Antisymmetry gives
extensionality of $D$.
\end{proof}

\section{Realizing a prescribed theory}\label{sec:models}

We give the interpretation explicitly. A $\lambda$-algebra is a
combinatory algebra satisfying all applicative identities whose
$\lambda$-translations are $\beta$-convertible, where $\K$ and $\Scomb$
translate to $\lambda xy.x$ and $\lambda xyz.xz(yz)$. A
$\lambda$-model is a $\lambda$-algebra satisfying~\eqref{eq:ms}
\cite[Sections~1.5 and~2.6]{Sel02}. In particular, the extension of a
$\lambda$-model in Section~\ref{sec:ext} is again a $\lambda$-model,
since identities pass to the extension and Lemma~\ref{lem:fresh}
gives~\eqref{eq:ord}.

For a consistent theory $T$, take the algebra $A$ of all open terms
modulo $T$. Write $\overline M$ for the class of $M$. Application
is induced by syntax and the two combinators are the classes of their
$\lambda$-translations. A congruence containing $\beta$ is closed under
capture-avoiding substitution. Indeed, abstract the variables to be
replaced and apply the abstractions to the replacing terms, using fresh
names to perform the substitutions simultaneously. Thus $A$ is a
$\lambda$-algebra. It satisfies~\eqref{eq:ms} as well. If
$\overline M t=\overline N t$ for all $t$, take $t=\overline z$ with
$z$ fresh for $M,N$ and abstract $z$. The result is
$\one\overline M=\one\overline N$, since the $\lambda$-translation
of $\one$ is $\beta$-convertible to $\lambda fz.fz$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Theorem~\ref{thm:ext} and Lemma~\ref{lem:fresh} to $A$ and $P$.
Interpret a constant $c$ by $\iota(\overline c)$. To each term $M$
associate an applicative polynomial $M^\circ$ with coefficients in $A$.
Translate variables and application homomorphically, constants to their
classes, and abstractions by
\[
                  (\lambda x.M)^\circ=\one([x]M^\circ).
\]
In $D$ use the same polynomial with coefficients mapped by $\iota$.
Write $\den M_\rho$ for evaluation at an assignment $\rho$ in either
algebra. In both cases
\[
 \den{\lambda x.M}_\rho\,t=\den M_{\rho[x:=t]},
 \qquad
 \one\den{\lambda x.M}_\rho=\den{\lambda x.M}_\rho.
\]
The first formula follows from bracket abstraction. The second uses
$\one(\one a)=\one a$, a consequence of~\eqref{eq:ms} since both $a$
and $\one a$ act alike. Together with~\eqref{eq:ms} the formulas uniquely
determine the value of an abstraction from the function it represents.
In $D$, condition~\eqref{eq:ord} also lifts pointwise comparison of
bodies to comparison of abstractions. It follows by induction on
$M$ that $\rho\mapsto\den M^D_\rho$ is monotone for the pointwise
order on assignments.

In $A$, for a substitution $\theta$ and $\rho(x)=\overline{\theta(x)}$,
we have
\begin{equation}\label{eq:term}
                       \den M^A_\rho=\overline{M\theta}.
\end{equation}
For the abstraction step of the induction take $M=\lambda x.N$ and
an arbitrary term $U$. We have
\[
 \den{\lambda x.N}^A_\rho\,\overline U
   =\den N^A_{\rho[x:=\overline U]}
   =\overline{N(\theta[x:=U])}
   =\overline{((\lambda x.N)\theta)U},
\]
where the last equality is $\beta$-conversion with capture-avoiding
substitution. Both sides of~\eqref{eq:term} for $\lambda x.N$ are
fixed by $\one$, the right side because it is the class of an
abstraction. Now use~\eqref{eq:ms}.

Every assignment on the finitely many free variables of a term admits
such representatives. It follows from~\eqref{eq:term} and substitution
closure that $M=_T N$ implies the polynomial identity
$M^\circ=N^\circ$ in $A$. It passes to $D$, giving the first implication
of~\eqref{eq:main}. Equality implies comparison. For the reverse
implication use the single assignment $\rho_0(x)=\iota(\overline x)$.
By~\eqref{eq:term} and preservation of polynomial evaluation,
\[
       \den M^D_{\rho_0}\le\den N^D_{\rho_0}
       \quad\Longrightarrow\quad
       \iota(\overline M)\le\iota(\overline N)
       \quad\Longrightarrow\quad
       \overline M=\overline N
\]
by~\eqref{eq:anti}. This proves all of~\eqref{eq:main}.

For the closed presentation, let $T_0$ consist of closed equations
and be closed under derivability of closed equations by the ordinary
$\lambda$-calculus rules. Use the congruence generated by $T_0$ and
$\beta$ on all terms. Its restriction to closed terms is $T_0$, so
consistency is preserved. The interpretation of a closed term is
independent of the assignment. Restricting~\eqref{eq:main} gives the
claim.
\end{proof}

For example, with $T=\lambda\beta\eta$ the open term model is
extensional, by applying two elements to a fresh variable and using
$\eta$. We thus obtain an extensional model containing any prescribed
poset in which all distinct closed-term values are incomparable.

\section{Two consequences of the obstruction}\label{sec:further}

\subsection{Congruence permutability}

A variety is \emph{congruence $k$-permutable} if for any two congruences
of any member, the two alternating relational products of length $k$
coincide. The Hagemann--Mitschke theorem~\cite[Theorem~2]{HM} says
that this is equivalent to the existence of $k-1$ ternary terms
satisfying~\eqref{eq:hm} throughout the variety.

\begin{corollary}\label{cor:var}
For every finite $k\ge 2$, every congruence $k$-permutable variety of
combinatory algebras is trivial. The same holds for varieties of
$\lambda$-abstraction algebras.
\end{corollary}

\begin{proof}
For combinatory algebras, represent the ternary terms by elements
of a nontrivial member and apply Theorem~\ref{thm:collapse}.

For $\lambda$-abstraction algebras we use Salibra's theorem
\cite{Sal00} in the form of~\cite[Section~3.1, Theorem~1]{MS}.
Every such variety is generated by the term algebra of a
$\lambda$-theory $T$. In this signature the names of the calculus
are constants, and abstraction in each name is a unary operation.
The algebraic variables of a ternary term are holes in a
$\lambda$-context. Substitution into them may bind names.

Suppose that the variety is nontrivial and the contexts
$H_1,H_2,\ldots,H_{k-1}$ witness permutability. Then $T$ is consistent.
Choose three distinct names $u,v,w$ absent from these contexts and
replace their holes by $u,v,w$, respectively. Call the resulting terms
$N_i$. Let $a_1,\ldots,a_s$ list all remaining free names in the
$N_i$ together, and put $I=\lambda z.z$. In the combinatory algebra
of closed terms modulo $T$, take the elements represented by
\[
       \lambda uvw.(\lambda a_1\ldots a_s.N_i)
                         \underbrace{I\cdots I}_{s}.
\]
On closed arguments the holes incur no capture. Evaluating the
displayed representatives amounts to filling the contexts and
applying the same closing operation to each result. It fixes the
closed arguments up to $\beta$ and preserves $T$-equality. Hence
these elements satisfy~\eqref{eq:hm} pointwise. The closed algebra
is nontrivial since identifying the two closed projections would
identify all terms by application. This contradicts
Theorem~\ref{thm:collapse}.
\end{proof}

The second assertion answers (P19) of~\cite[Section~7.3]{MS}.
The distinction between names and holes is why the proof passes
to closed arguments.

\subsection{A parameterized fixed-point operator on one object}

There is also a consequence for categories with finite products. We use
the two conditions of Simpson and Plotkin~\cite[Definition~2.2]{SP}
at a single object. The fixed-point argument works even if the codes
for endomorphisms and the points they act on have different types.

\begin{theorem}\label{thm:dagger}
Let $\mathcal C$ be a locally small category with finite products.
Fix an object $A$. For each $X$ suppose we have an operation
$f\mapsto f^\dagger$ from $\mathcal C(X\times A,A)$ to
$\mathcal C(X,A)$ satisfying
\[
 f^\dagger=f\circ\langle\id_X,f^\dagger\rangle,\qquad
 (f\circ(g\times\id_A))^\dagger=f^\dagger\circ g
 \quad(g:Z\to X).
\]
If there are arrows $m_i:A^3\to A$ satisfying~\eqref{eq:hm} as
identities of arrows $A^2\to A$, then $A$ is terminal.
\end{theorem}

\begin{proof}
We spell out the interpretation of the code operations in
Section~\ref{sec:algebra}. At stage $X$ let the values and codes be
\[
    V(X)=\mathcal C(X,A),\qquad U(X)=\mathcal C(X\times A,A).
\]
Reindex along $g:Z\to X$ by precomposing with $g$ and
$g\times\id_A$, respectively. As expressions take families of
operations on finitely many value and code arguments that commute
with reindexing. These include the projections, are closed under
substitution, and include pointwise application of the $m_i$ to
values. For codes $t,u$ and a value $a$ at $X$ put
\[
  ta=t\circ\langle\id_X,a\rangle,\qquad
  t\comp u=t\circ\langle\pi_1,u\rangle,\qquad
  \Y t=t^\dagger .
\]
These operations commute with reindexing, by the parameter identity
in the case of $\Y$. They satisfy $(t\comp u)a=t(ua)$ and
$\Y t=t(\Y t)$.

A value expression $H(\gamma,s)$ with one further value argument $s$
has a code $[s]H$ depending on the other arguments $\gamma$. At $X$
take the arrow
\[
           H_{X\times A}(\pi_1^*\gamma,\pi_2):X\times A\to A ,
\]
where $\pi_1^*$ denotes reindexing. Naturality of $H$ along
$\langle\id_X,a\rangle$ gives $([s]H)a=H_X(\gamma,a)$, and naturality
along $g\times\id_A$ gives reindexing of the code itself.

In~\eqref{eq:pick} take $F,\sigma$ from values to values and $J$ from
codes to values. The families $\ell,v$ in~\eqref{eq:shift} map values
to codes and $D$ maps pairs of values to codes. In Definition~\ref{def:sync}
allow both types of parameter and require the solution to commute
with reindexing. Each fixed point in~\eqref{eq:four} and each simultaneous
equation in Lemma~\ref{lem:join} is solved in the value type, so the
construction gives such a solution.

In Proposition~\ref{prop:sync}
use the two families $C_i(p,q)=[s]m_i(s,p,q)$ and
$B_i(p,q)=[s]m_i(p,q,s)$. In particular $R_i(p)=B_i(p,p)$ and the
second witness for adjacent indices is $E(p,q)=B_{i+1}(p,q)$.
This gives both $\ell\syn r$ and~\eqref{eq:twoid} uniformly in the
parameters. In Section~\ref{sec:transfer} use
$B_i(a,c)$ for the code $m_i a c$ and treat $a,b$ as value parameters.
The calculation equates any two values at every stage. In particular
$\mathcal C(X,A)$ has at most one element. It contains
$\pi_2^\dagger$ for $\pi_2:X\times A\to A$, proving terminality.
\end{proof}

\section{Formal verification}\label{sec:lean}

The development uses Lean~4.36.0 with only \texttt{Init}. The
declarations below are in the namespace \texttt{Selinger}.
The statement \texttt{noChain} takes the two combinatory equations and
a chain of arbitrary finite length as in Theorem~\ref{thm:collapse}.
The operation indices in Lean start at zero.
The proof of Lemma~\ref{lem:join} is \texttt{Sync.join}.
Polynomial dependence is expressed using a class of admissible
families closed under constants and application. A family with one
more input is admissible if it has an admissible family of codes.
This implements the parameter clause of Definition~\ref{def:sync}.

For Theorem~\ref{thm:ext}, \texttt{extension} gives both embeddings
and preservation and reflection of identities. For the same construction
and any $P$, \texttt{Ext.extensional} and \texttt{Ext.pointwise} give
the extensional case. The statement \texttt{plotkin} takes $P=\mathbb N$
to obtain a strict pair.

Terms use de Bruijn indices. The development derives substitution
closure from congruence and $\beta$, constructs the open term model
and proves the interpretation laws, including monotonicity under
abstraction. For Theorem~\ref{thm:main}, \texttt{realize} gives
\eqref{eq:main} for a prescribed $P$ and \texttt{order\_complete}
gives a strict pair. For closed theories, \texttt{closed\_order\_complete}
gives a strict pair and exact agreement on closed equations.
For both equivalences on closed terms and arbitrary $P$, apply
\texttt{realize} to the generated theory using \texttt{ClosedTheory.consistent}.
The restriction in Section~\ref{sec:models} uses \texttt{ClosedTheory.closed}
and \texttt{Derives.given} for the two directions and
\texttt{Model.closed\_eq} for independence of the assignment.
The observation on connected components and Section~\ref{sec:further}
lie outside the formalization.

The single file \texttt{OrderCompleteness.lean} includes the proofs and
an audit of their axiom dependencies. The proof of \texttt{noChain}
uses propositional extensionality and quotient soundness. The model
construction also uses classical choice.

\end{document}